\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=23mm,bottom=23mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm}
\usepackage{newtxmath}
\usepackage{booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,allcolors=black]{hyperref}
\hypersetup{pdftitle={Real zeros of polynomials with exchangeable Gaussian scales}}
\definecolor{slate}{HTML}{40566C}
\DeclareMathOperator{\Ex}{\mathbb{E}}
\begin{document}
\begin{center}
{\LARGE\bfseries Real zeros of polynomials with\\exchangeable Gaussian scales}
\end{center}
\textbf{Abstract.} We give a computer-assisted argument for a harmonic upper bound on the expected number of real zeros. The bound is sharp at each fixed degree. Each coefficient is a standard Gaussian multiplied by a positive scale. The scales may be dependent and arbitrarily heavy-tailed, provided their joint law is exchangeable and independent of the Gaussians. A deletion identity reduces the estimate to a sum of angles. A finite check in three real variables handles all degrees at once.

\section{Statement and scope}
Write $H_m=\sum_{i=1}^m 1/i$ and let $N(P)$ count the distinct real zeros of $P$.

\textbf{Theorem 1.} Fix $m\ge 1$ and positive finite numbers $a_1,\ldots,a_m$. Let $\sigma$ be a uniform random permutation of $1,\ldots,m$ and $Z_1,\ldots,Z_m$ independent standard normal variables independent of $\sigma$. For
\[
P(X)=\sum_{j=0}^{m-1} a_{\sigma(j+1)} Z_{j+1} X^j
\]
we have \[
\Ex N(P) \le  2(H_m-1).
\]
The bound also holds for an exchangeable vector of almost surely positive, finite scales independent of the normals. For each fixed degree the supremum equals this bound even for independent identically distributed scales.

Indeed, a fresh independent uniform permutation preserves the joint law of exchangeable scales. Conditioning on the scale vector then yields the second assertion from the first. In particular one may use independent copies of any centered Gaussian scale mixture with strictly positive finite scale. We require no moment condition on the mixing law.

A scale law that assigns positive probability to zero is outside the statement. The argument does not cover arbitrary symmetric atomless coefficient laws.

\textbf{Formal proof.} Lean 4 with Mathlib checks Theorem 1 and the separated limit in Proposition 6 (\texttt{Shepp.Scales.upper}, \texttt{Shepp.Scales.sharp}) using a separate finite cover. The Lean project is at \url{https://github.com/wilhelmklopp/chad-conjecture}, tag \texttt{gaussian-scales}. The Python programs, numerical illustration and literature comparisons are outside its scope.

\textbf{Relation to earlier work.} The closest approach is S\"oze \cite[Theorem 1, Corollary 2 and \S2]{soze}. For $n=m-1\ge 2$ and any exchangeable real coefficients, S\"oze's bound is $C \log n$ for the expected number of \textbf{nonzero} real roots counted with multiplicity, assigning count zero to the identically zero polynomial. The absolute constant $C$ is unspecified. We use S\"oze's double partial sums and Descartes' rule applied to $P(X)/(1-X)^2$. Our estimate for those sign changes uses the Gaussian angle increment on deletion of the last coefficient.

Logan and Shepp \cite{logan} and Shepp and Farahmand \cite{farahmand} obtain logarithmic asymptotics for particular fixed coefficient laws. Section 5 compares those results with the fixed-degree optimization in \S6.

We give the reduction in \S2, two estimates uniform in the degree in \S3, an analytic boundary argument in \S4 and a reproducible finite verification in \S5. Section 6 gives the sharpness construction. All angles are in radians.

\newpage
\section{From zeros to a deletion inequality}
Write $c_j$ for the coefficient of $X^j$. Starting at the origin at rest, add $c_j$ to the velocity at time $j$ and move at constant velocity between updates. After the last update continue indefinitely. The position at integer time $l+1$ is
\[
S(l+1)=\sum_{j=0}^{\min(l,m-1)} (l+1-j)c_j=[X^l]\frac{P(X)}{(1-X)^2}.
\]
Let $f$ be twice the expected number of changes of side of the origin, excluding departure at time zero. Almost surely the leading coefficient, final velocity and all positive integer positions are nonzero by nondegenerate Gaussianity. Thus each change of side corresponds to a sign change in this sequence. There are finitely many since the final ray crosses at most once.

\textbf{Lemma 2.} $\Ex N(P) \le  2 f$.

\textbf{Proof.} Almost surely the roots are simple. For a nonconstant polynomial, condition on the permutation and all coefficients except the constant. Only finitely many constant terms can produce a common root with the derivative. Each truncation of the series above has at most the total number of changes of side as positive roots by Descartes' rule. On disjoint compact intervals surrounding the roots in $(0,1)$ the truncations converge uniformly. Eventually each interval gives a sign change. This bounds the number of roots there by the number of changes of side. There are almost surely no roots at $-1,0,1$. Sign symmetry and reversal give equal expected counts on the four intervals cut out by these three points, proving the assertion. $\square$

Normalize the variances to shares $x_i=\frac{a_i^2}{\sum_j a_j^2}$. A common positive factor does not affect $f$. Let $A f$ denote the average of $f$ over all single deletions, renormalizing and randomly ordering the survivors. Fix label $i$ last and put $x=x_i$. At time $m-1$ the position is the sum of previous kicks weighted by their ages $L_j$, a uniform ordering of $1,\ldots,m-1$. Write $\mu,s$ for the mean and standard deviation of those ages after deleting label $i$ with weights $q_j=\frac{x_j}{1-x}$ for $j\ne i$.

\textbf{Lemma 3.} For $m\ge 2$,
\[
m(f-Af)=\frac{2}{\pi}\sum_i\Ex D_i,\quad D_i=D\left(x_i,\frac{s}{\mu}\right),\quad D(x,z)=\int_0^x\frac{du}{2\sqrt{1-u}\sqrt{z^2+u}}.
\]
\textbf{Proof.} The paths agree up to the last update. The chance of a later crossing is the probability that the position and final velocity have opposite signs. By rotational invariance this is the angle between their coefficient vectors in standard Gaussian coordinates divided by $\pi$. Before and after the update, the cosines are $c=\frac{\mu}{\sqrt{\mu^2+s^2}}$ and $c \sqrt{1-x}$. Since $\arccos u=\pi/2-\arcsin u$, the angle increment $\arcsin c-\arcsin(c \sqrt{1-x})$ equals the integral by differentiation in $x$ at fixed $c$. Average over the last label. $\square$

For $m=2$, $s=0$ and the two increments are $\arcsin \sqrt{x_1}$ and $\arcsin \sqrt{1-x_1}$. Their sum is $\pi/2$, giving equality in the deletion inequality. All subsequent angle estimates assume $m\ge 3$, so the surviving ages have positive variance. It remains to show $\sum_i \Ex D_i \le  \pi/2$ for $m\ge 3$. This gives $f\le A f+1/m$, so induction from $f=0$ at $m=1$ finishes the upper bound by Lemma 2.

\newpage
\section{Two estimates independent of the number of terms}
Throughout this section $m\ge 3$, hence $s>0$. Expectations refer to the random ages, or to the indicated auxiliary random variables. Let $G$ have density $2(1-g)$ on $[0,1]$. Set
\[
H(r)=\sqrt{(1-r)\max(2,4r)},\quad r=\max_{j\ne i}q_j,\quad h=H(r).
\]
\textbf{Lemma 4 (pair estimate).} $\Ex D_i \le  \Ex D(x,h G)$. Any smaller nonnegative value of $h$ also works. Indeed $h^2=H(r)^2$ equals $2(1-r)$ up to $r=1/2$ and $4r(1-r)$ thereafter. Both pieces decrease on their respective intervals and agree at the join. Thus increasing the upper bound for $r$ can only decrease the chosen $h$.

\textbf{Proof.} Reversing all ages replaces $\mu$ by $m-\mu$ at fixed $s$. The integrand depends on $\mu$ through $\frac{\mu}{\sqrt{s^2+u\mu^2}}$, whose derivative $\frac{s^2}{(s^2+u\mu^2)^{3/2}}$ is nonincreasing. Averaging opposite orders therefore gives $\Ex D_i\le\Ex D(x,\frac{2s}{m})$. Now
\[
\left(\frac{2s}{m}\right)^2=\sum_{j<l}4q_jq_l\left(\frac{L_j-L_l}{m}\right)^2,\quad W=\sum_{j<l}4q_jq_l=2\left(1-\sum_j q_j^2\right)\ge h^2,
\]
where all indices omit $i$. Use $\sum q_j^2\le \min(r,r^2+(1-r)^2)$. The integral is convex and decreasing in $z^2$. Apply Jensen with weights $\frac{4q_jq_l}{W}$ and then use the common distribution of each absolute rank difference $\Delta$. The upper bound becomes $\Ex D(x,\frac{\sqrt{W}\Delta}{m})\le\Ex D(x,\frac{h\Delta}{m})$.

In addition, $D$ is convex in $z\ge 0$ since
\[
\partial_z D(x,z)=-\frac{1-\frac{\sqrt{1-x}\,z}{\sqrt{x+z^2}}}{1+z^2}
\]
is nondecreasing. Couple the ranks to $m-1$ independent uniforms on $[0,1]$. Given the ranks of two labels, their expected absolute difference is $\Delta/m$, by the uniform spacing means. Apply conditional Jensen again. The unconditional difference in absolute value has the law of $G$. $\square$

For subsequent use, the integral gives two elementary inequalities.
\begin{align} D(x,z)&\le\arcsin\sqrt{x}-\sqrt{x}+\sqrt{x+z^2}-z,\\ D(x,z)&\le\frac{2(\sqrt{x+z^2}-z)}{1+\sqrt{1-x}}. \end{align}
For (1), lower bound $D(x,0)-D(x,z)$ by replacing $1/\sqrt{1-u}$ by one in the nonnegative difference. For (2), the two factors of the integrand vary in opposite directions, so the average of their product is at most the product of their averages. The endpoint singularity at $z=0$ is integrable.

\newpage
\textbf{Lemma 5 (capped shares).} Suppose we can allocate mass $v>0$ among the surviving labels, using no more than each original share and at most $v/k$ per label, for $k=3$ or $4$. The allocation is independent of the ages. Then
\[
\frac{\Ex D_i}{x}\le\sqrt{\frac{k^3}{8(k-2)^2v}}.
\]
\textbf{Proof.} Let $s_0$ be the standard deviation of the ages with the normalized allocation. Variance under a mixture gives $s^2\ge\frac{v s_0^2}{1-x}$. Apply reversal as in Lemma 4, bound the second radical of the integrand below by $\frac{2s}{m}$, and integrate the other factor. This yields
\[
\frac{\Ex D_i}{x}\le\frac{\sqrt{1-x}}{1+\sqrt{1-x}}\frac{m}{2\sqrt v}\Ex\left(\frac{1}{s_0}\right).
\]
Variance is concave in the normalized weights. Composing it with the decreasing convex inverse square root gives a convex function. Every vertex of the simplex with weights capped at $1/k$ is uniform on $k$ labels. Indeed any two strictly intermediate entries could be varied in opposite directions, and the sum constraint rules out a single intermediate entry. By convexity it suffices to bound the average at such a vertex.

If $R$ is the range of these $k$ ranks, the extreme pair alone gives $s_0^2\ge R^2/(2k)$. In the uniform coupling, the range $U$ of the corresponding $k$ uniforms has conditional mean $R/m$ given the ranks. Thus $\Ex(\frac{1}{R})\le\frac{\Ex(1/U)}{m}$ by Jensen. The range density $k(k-1)u^{k-2}(1-u)$ gives $\Ex(1/U)=k/(k-2)$. Using $\frac{\sqrt{1-x}}{1+\sqrt{1-x}}\le\frac12$ gives the result. $\square$

Order the original shares $a\ge b\ge\cdots$ and let $t=1-a-b$. We call all but the first two the tail. For a deleted tail share $x$, a valid mass for Lemma 5, when positive, is
\[
v_k=\min_{0\le j<k}\frac{k}{k-j}(1-x-M_j),\quad M_0=0,\quad M_j=a+(j-1)b\quad(j\ge1).
\]
Indeed clip each remaining share at $v_k/k$. If at least $k$ are clipped, enough mass remains. If exactly $j<k$ are clipped, the total after clipping is at least $\frac{jv_k}{k}+1-x-M_j\ge v_k$. Trim the excess. For $m-1<k$, taking $j=m-1$ makes the minimum nonpositive and prevents use of the estimate.

\section{Analytic boundary estimate}
Assume $0<t\le 1/100$. Write $d_x=\Ex D_i$ for a share $x=x_i$. By Lemma 4 and (1) the saving $\arcsin \sqrt{x}-d_x$ is at least
\[
\frac{h_0}{3}-\frac{h_0^2}{12\sqrt{x}}\quad(0\le h_0\le h).
\]
Indeed (1) bounds the saving below by the mean of $z+\sqrt{x}-\sqrt{x+z^2}$ at $z=h G$. The derivative in $z$ is $1-\frac{z}{\sqrt{x+z^2}}>0$. Thus replacing $h$ by $h_0\le h$ preserves a lower bound. Use $\sqrt{x+z^2}\le\sqrt{x}+\frac{z^2}{2\sqrt{x}}$, $\Ex G=1/3$ and $\Ex G^2=1/6$.

\newpage
For a tail share put $p=x/t$ and $T_x=\frac{\sqrt{t}\,d_x}{x}$. A uniform bound $T_x\le M$ bounds the entire tail by $M \sqrt{t}$.

\textbf{Case 1. The second share is small, $b\le 0.05$.} For $p\ge 0.31$, use (2) at $z=0$ to obtain
\[
T_x\le\frac{2}{(1+\sqrt{0.99})\sqrt{0.31}}<1.81.
\]
For $p<0.31$ the three entries in $v_3/t$ are
\[
\frac{1-x}{t},\quad \frac32\left(\frac{b}{t}+1-p\right),\quad 3(1-p).
\]
All are at least $1.5$ since $b\ge x$. Thus $T_x\le\sqrt{\frac{27/8}{1.5}}=1.5$.

For deletion of $a$, the largest remaining normalized share is $b/(b+t)$. If $b<t$, $h\ge 1\ge 10\sqrt{t}$. Otherwise $\frac{h}{\sqrt{t}}=\frac{2\sqrt{b}}{b+t}$ decreases as $b$ increases at fixed $t$. Substitute $b=0.05$ and then $t=0.01$ to get $h\ge 7.4\sqrt{t}$ in either case. Since $a\ge 0.94$, the saving on $a$ alone divided by $\sqrt{t}$ exceeds
\[
\frac{7.4}{3}-\frac{0.1\cdot7.4^2}{12\sqrt{0.94}}>1.99.
\]

\textbf{Case 2. The second share is larger, $b\ge 0.05$.} For $p<1/4$ the same three entries are at least $2.25$ since $b\ge 5t$. Hence $T_x\le\sqrt{\frac{27/8}{2.25}}<1.225$. Otherwise $h\ge 2\sqrt{a b}\ge 2\sqrt{0.49 \cdot 0.05}\ge 3\sqrt{t}$. To see the first bound, when $a/(1-x)<1/2$ use $h\ge 1\ge 2\sqrt{a b}$. Otherwise use $1-x-a\ge b$ in $H$. Rationalizing (2) gives
\[
T_x\le\frac{2}{1+\sqrt{0.99}}\Ex\left[\frac{1}{\sqrt{1/4+9G^2}+3G}\right].
\]
The integrand is at most two for $G<1/6$ and at most $\dfrac{1}{\sqrt{\tfrac{1}{2}}\, + \,\tfrac{1}{2}}<0.83$ otherwise. The two probabilities are $11/36$ and $25/36$, giving $T_x<1.20$.

Since $a\ge (1-t)/2\ge 0.495$ and $b\ge 0.05$, both are at least $5t$ and $b/(b+t)\ge 5/6$. On deleting $a$, the largest remaining normalized share is $b/(b+t)$. Since $t/b\le 1/5$, we may take the following $h_0$.
\[
h=\frac{2\sqrt{bt}}{b+t}=\frac{2}{1+t/b}\sqrt{\frac tb}\ge\frac53\sqrt{\frac tb}=h_0.
\]
On deleting $b$, use $t/a\le 1/5$ in exactly the same calculation to obtain $h_0=(5/3)\sqrt{t/a}$. The two savings together divided by $\sqrt{t}$ are at least
\[
\left(\frac{1}{\sqrt a}+\frac{1}{\sqrt b}\right)\left(\frac59-\frac{25}{108}\sqrt{\frac{t}{ab}}\right)>1.26.
\]
Indeed $a b \ge  b(0.99-b)\ge 0.047$ on $0.05\le b\le 0.5$, and the first factor is at least $2 \sqrt{2}$ by convexity. Every saving is nonnegative since $D(x,z)\le D(x,0)$. Thus in either case the savings exceed the total tail cost. Since $\arcsin \sqrt{a}+\arcsin \sqrt{b}\le \pi/2$, the required angle bound follows.

\newpage
\section{Finite verification away from the boundary}
Suppose $t\ge 1/100$. We verify the stronger inequality $\sum_i \Ex D_i\le 157/100<\pi/2$. There are just three coordinates $(a,b,x)$ where $x$ is a single tail share. The following specifications describe the complete rational check in the accompanying file \texttt{anc/boxes.py}.

\textbf{Bounding a share.} For $x \in [l,u]$, $0<l\le u<1$, with every other share at most $w$, use $r\le \rho=\min(1,w/(1-u))$ in Lemma 4. Rationalize (2), divide by $x$ and take $h=H(\rho)$. Then $d_x/x$ is at most
\[
\frac{2}{1+\sqrt{1-u}}\int_0^1\frac{2(1-g)}{\sqrt{l+(hg)^2}+hg}\,dg.
\]
The reciprocal kernel equals $\frac{\sqrt{l+(hg)^2}-hg}{l}$, hence is positive, decreasing and convex in $g$. Multiplication by $2(1-g)$ preserves convexity, as the product rule shows. The composite trapezoid sum on 20 equal intervals is therefore an upper bound. Denote its outward rounded value including the prefactor by $Q(l,u,w)$. Round each radical down, including $h$, in the denominator form. For a rational $y\ge 0$ the operation is
\[
10^{-9}\left\lfloor\sqrt{\left\lfloor 10^{18}y\right\rfloor}\right\rfloor.
\]
The integer square root and rational arithmetic require no floating point assumption. Both a smaller $h$ and smaller denominator radicals increase the bound.

\textbf{Box test.} Start with the unit cube. Write lower endpoints $a_0,b_0,x_0$ and upper endpoints $a_1,b_1,x_1$. Replace $a_1$ by $\min(a_1,0.99-b_0)$, then $b_1$ by $\min(b_1,a_1,0.99-a_0)$, then $x_1$ by $\min(x_1,b_1,1-a_0-b_0)$. These are necessary bounds. Discard a box only if some lower endpoint exceeds its upper endpoint.

Bound $d_a,d_b$ by $a_1 Q(a_1,a_1,b_1)$ and $b_1 Q(b_1,b_1,a_1)$ respectively, interpreting a zero upper endpoint as zero contribution. This uses the \textbf{undivided} bound (2), which increases with $x$ and decreases with $h$. Set
\[
\beta=\frac{157/100-a_1 Q(a_1,a_1,b_1)-b_1 Q(b_1,b_1,a_1)}{1-a_0-b_0}.
\]
If $\beta>0$, close the box if either of the following holds.
\begin{enumerate}
\item In the expression for $v_k$ replace $a,b,x$ by $a_1,b_1,x_1$ to obtain a lower bound $v$. For $k=3$ or $4$, $8(k-2)^2 v \beta^2\ge k^3$ certifies $d_x/x\le \beta$.
\item If $x_0>0$, the test $Q(x_0,x_1,a_1)\le \beta$ gives the same conclusion.
\end{enumerate}

The clipped upper bounds on the two leading costs make the numerator of $\beta$ smaller, and $1-a_0-b_0\ge t$. Hence when $\beta>0$,
\[
\frac{d_x}{x}\le\beta\le\frac{157/100-d_a-d_b}{t}.
\]
Here $d_a$ and $d_b$ are the \textbf{actual} expected increments for this list. They are independent of the box used to certify $x$. Multiply by $x$ and sum over the tail, whose shares add to $t$. The bound follows even when the shares are certified in different boxes.

\newpage
\textbf{Coverage and reproduction.} If neither test succeeds, including when $\beta\le 0$, bisect a longest clipped side at its rational midpoint, taking the first coordinate in a tie. Both children include the midpoint. The program raises an exception at any unresolved node of depth 54. From the project directory run \texttt{python3 anc/boxes.py} with the Python standard library. There were 14,846 bisections and 14,847 leaves.

\begin{center}
\begin{tabular}{lr}
\toprule
\textbf{Leaf type}&\textbf{Number}\\
\midrule
Empty after clipping & 132\\
Capped shares, $k=3$ & 8,555\\
Capped shares, $k=4$ & 180\\
Pair estimate & 5,980\\
\bottomrule
\end{tabular}
\end{center}

This finishes the angle bound in all cases and hence the upper bound of Theorem 1. The finite part verifies inequalities over entire intervals. It makes no assumption on how many tail shares there are or on their probability law.

\textbf{Second check and its limits.} A second implementation, \texttt{anc/mybox2.py}, uses coordinates $(t,b,x)$, rational subdivision and 160-bit Arb interval arithmetic. It integrates the pair kernel in closed form and can use either (1) or (2) for each leading share. Each choice is an upper bound, so a floating-point comparison of their midpoints merely selects which valid estimate to test. The final comparisons use interval bounds.

Running \texttt{python3 anc/mybox2.py 1/1000} with python-flint 0.9.0 gave 24,452 splits and 24,453 terminal boxes, at maximum depth 35. The second cover checks the angle bound against $\pi/2$ throughout $t\ge 1/1000$. On $1/1000\le t\le 1/100$ it bypasses the estimates of \S4. Both programs take Lemmas 4 and 5, inequalities (1) and (2) and the formula for $v_k$ as inputs. For $0<t<1/1000$ there is no second rigorous cover. The proof uses the analytic estimates of \S4 there. Neither random sampling nor the second implementation is needed for the proof.

\textbf{Comparison with fixed-law asymptotics.} Logan and Shepp \cite[pp. 308--309]{logan} take iid coefficients with characteristic function $\exp(-|z|^\alpha)$, $0<\alpha\le 2$. Their expected real count is asymptotic to $c(\alpha) \log n$, with $c(2)=2/\pi$ and $c(0^+)=1$. Shepp and Farahmand \cite[p. 196]{farahmand} state that $c(\alpha)$ decreases with $\alpha$.

Shepp and Farahmand \cite[pp. 196--197]{farahmand} study a different iid family with characteristic function $\exp(-A(\ln(1/|z|))^{-a})$ for $0<|z|<1$, equal to one at zero and zero for $|z|\ge 1$. For $a>1$ and $A\ge a^{a-1}$ they give an asymptotic mean of $\frac{a-1}{a-1/2}\ln n$. This family lies outside the positive Gaussian scale mixtures, whose characteristic functions are strictly positive. 

Shepp and Farahmand \cite[p. 197]{farahmand} suggest a leading constant of at most one for each fixed iid law. There is no conflict with Proposition 6. The approximating laws can vary with the degree, and we send the scale parameter to infinity at fixed degree without interchanging limits.

\section{Sharpness for each fixed degree}

\textbf{Proposition 6.} Fix $m\ge 2$ and $q>m$. For $\lambda>0$ take the $m$ scales
\[
\exp(-\lambda q^k), \quad k=0,\ldots,m-1,
\]
in uniform random order. As $\lambda$ tends to infinity, $\Ex N(P)$ tends to $2(H_m-1)$. This limit is also the supremum over iid positive finite scale laws for this fixed $m$. For $m=1$ the count is almost surely zero.

\newpage
\setlength{\parskip}{3pt}
\textbf{Proof.} Write the coefficient of $X^j$ as $Z_{j+1} \exp(-\ell_j)$. In the first construction $\ell_j=\lambda q^{K_j}$ with $(K_j)$ a uniform permutation of $0,\ldots,m-1$. In the iid construction take $\ell_j=B^{U_j}$ with independent uniforms $U_j$ on $(0,1)$ and let $B>1$ tend to infinity. For each finite $B>1$ the scales are iid copies of $\exp(-B^U)$ in $(e^{-B},e^{-1})$. Use the same permutation or uniforms and the same independent normals throughout the limit.

In either construction the order of the $\ell_j$ is uniform, almost surely fixed throughout the limit and independent of the signs. The smallest $\ell_j$ tends to infinity. Eventually the ratio of any larger $\ell_i$ to any smaller $\ell_j$ is at least $q$. In the iid case fix any $q>m$. The ratio claim follows from $B^{U_i-U_j}$ tending to infinity whenever $U_i>U_j$.

Since $q>m$, we can choose $1<c<(q-1)/(m-1)$. Index zero is a record, and $j>0$ is a record when $\ell_j$ is smaller than all preceding values. For each record consider $\xi_j=\exp(-c \ell_j)$ in $(0,1)$. At this point the ratio of the absolute monomial of index $i\ne j$ to that of index $j$ is
\[
\left|\frac{Z_{i+1}}{Z_{j+1}}\right|\exp(-\ell_i+(1+c(j-i))\ell_j).
\]
For $i<j$, since $j$ is a record, $\ell_i\ge q \ell_j$ eventually. Thus the exponent is eventually at most $-(q-1-c(m-1))\ell_j$. For $i>j$, since $\ell_i>0$, it is at most $-(c-1)\ell_j$. Each ratio tends to zero. There are finitely many monomials and the normals are nonzero almost surely. Thus eventually the sign of $P(\xi_j)$ is the sign of $Z_{j+1}$ at every record simultaneously.

The record points strictly increase with the indices. Every change of sign between consecutive records therefore forces a distinct root in the intervening open interval. Index $j$ is a record with probability $1/(j+1)$, so the expected number of records is $H_m$. Conditional on their indices the record signs are independent fair signs. Fatou's lemma along any sequence tending to infinity gives a lower limit of $(H_m-1)/2$ for the expected number of roots in $(0,1)$. Exchangeability and sign symmetry give equal expectations on the four intervals of Lemma 2. Thus the lower limit on the line is at least $2(H_m-1)$. Theorem 1 supplies the matching upper bound. $\square$

\textbf{Numerical illustration.} At $\lambda=4$ and $q=6$ the computed means for $m=3,4,5$ are respectively $1.66667$, $2.16667$ and $2.56667$. These agree with the bound to five decimal places. They are numerical integrations, and no exact equality at these finite scales is asserted.

Put $X=\exp(-u)$. Normalize the vector with entries $\exp(-\ell_j-j u)$ to a unit vector $v$. Give index $j$ mass $v_j^2$ and write $\mu$ for its mean. Since $(v_j)'=(\mu-j)v_j$, where the prime denotes $\frac{d}{du}$, the speed is the index standard deviation. The Gaussian sign-change probability between two points is their angle divided by $\pi$. Summing on refining dyadic grids gives the Edelman--Kostlan \cite{edelman} root density $\|v'\|/\pi$. Indeed, on compact intervals grid counts converge almost surely to the simple-root count and are bounded by the degree.

The script \texttt{anc/separated.py} averages over permutations, integrates on $[0,\max_j \ell_j+65]$ and multiplies by four by Lemma 2's symmetries. It uses 32 and 64 Gauss--Legendre nodes per subinterval near monomial crossings. No error bound is claimed.

\textbf{Disclosure.} This is AI work. Gemini and Claude each read both the upper bound and the sharpness argument. No human has checked this work. We make no claim of publication priority.

\begingroup
\setlength{\parskip}{0pt}
\renewcommand{\refname}
\endgroup
\end{document}